\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\title{The asymptotic number of sums of powers of consecutive primes}
\author{Daniel Cahill}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $s_k(x)$ count nonempty sums of $k$th powers of consecutive primes not exceeding $x$, with each representation counted separately. We obtain the asymptotic equivalent for every fixed integer $k\ge 2$ and real $x\to\infty$:
\[
s_k(x)\sim \frac{k+1}{2}B\!\left(\frac1{k+1},1-\frac2{k+1}\right)
\frac{x^{2/(k+1)}}{(\log x)^{2k/(k+1)}}.
\]
This answers the constant question in O'Sullivan, Sorenson and Stahl (2024), including an asymptotic for the corresponding square-power representation count. The proof uses the prime number theorem, asymptotics of partial sums, inversion at a moving endpoint, and an integrable uniform tail bound. An accompanying Lean 4 development proves the exact multiplicity count, the asymptotic equivalent on real thresholds, positivity of the constant, and its beta-function evaluation.
\end{abstract}

\section{Statement and prior work}
Write $p_0=2,p_1=3,\ldots$ for the primes and
\[
F_k(n)=\sum_{0\le r<n}p_r^k,\qquad
s_k(x)=\#\{(i,j)\in\N^2:i<j,\ F_k(j)-F_k(i)\le x\}.
\]
This is the count of representations, not of distinct represented integers. Each endpoint pair contributes once even when two pairs represent the same number. Equivalently, it is the sum of the numbers of representations of integers at most $x$. We treat all fixed integers $k>1$; the case $k=1$ has different tail behavior.

Tongsomporn, Wananiyakul and Steuding \cite{TWS} motivated the related square-power asymptotic question, while explicitly setting aside the issue of multiple representations. O'Sullivan, Sorenson and Stahl \cite[Section 6]{OSS} raised the possibility of an asymptotic constant following their bounds and algorithms for $k>1$. Our result addresses that question with its original multiplicity convention. It does not assert an asymptotic for the number of distinct representable integers.

Moore and Sorenson \cite[Section 2]{MS} subsequently derived explicit estimates for the same representation count. In the proof of their upper bound they retain $\log(x/M)$, where $M$ is the longest permissible block length. This distinction matters for the leading coefficient. We instead count the permissible endpoints at each starting index and integrate their limiting profile.

\begin{theorem}\label{main}
For every fixed integer $k\ge2$, as real $x\to\infty$,
\[
s_k(x)\sim C_k x^{2/(k+1)}(\log x)^{-2k/(k+1)},
\qquad
C_k=\frac{k+1}{2}B\left(\frac1{k+1},1-\frac2{k+1}\right).
\]
Here $B(a,b)=\int_0^1t^{a-1}(1-t)^{b-1}\,dt$ for $a,b>0$.
\end{theorem}
\section{Prefix sums and asymptotic scale}
Throughout set $q=k+1$. The prime number theorem implies $p_n\sim n\log n$, since indexing from zero rather than one makes no difference to the asymptotic. For $n\to\infty$,
\begin{equation}\label{prefix}
F_k(n)\sim G(n):=\frac{n^q(\log n)^k}{q}.
\end{equation}
Indeed, for $t>1$,
\[
G'(t)=(t\log t)^k+\frac{k}{q}t^k(\log t)^{k-1}.
\]
The mean value theorem gives $G(n+1)-G(n)\sim (n\log n)^k$. Summing the asymptotic positive increments gives \eqref{prefix}. More explicitly, on a sufficiently large tail the two increments differ by at most any fixed $\varepsilon>0$ times the model increment; the accumulated tail error is at most $\varepsilon G(n)$, and the finite initial error becomes negligible.

It suffices first to take $x$ integral. Following the scale in \cite[Lemma 2]{OSS}, let
\[
m=m_k(x)=\max\{n\ge0:F_k(n)\le x\}.
\]
All maxima in the proof exist: $F_k$ is strictly increasing with $F_k(n)\ge n$. Moreover, $m\to\infty$. The bounds
$F_k(m)\le x<F_k(m+1)$ and \eqref{prefix} give
\begin{equation}\label{scale}
\frac{x}{G(m)}\longrightarrow1.
\end{equation}
Taking logarithms yields $\log x/\log m\to q$, because
$\log G(m)=q\log m+k\log\log m-\log q$. Consequently,
\begin{equation}\label{norm}
m^2\sim q^2 x^{2/q}(\log x)^{-2k/q}.
\end{equation}
For each fixed $u\ge0$, \eqref{prefix} and $\lfloor mu\rfloor/m\to u$ imply
\begin{equation}\label{scaled}
\frac{F_k(\lfloor mu\rfloor)}{G(m)}\longrightarrow u^q.
\end{equation}
If $u=0$ the numerator is identically zero; for $u>0$ the logarithms of $\lfloor mu\rfloor$ and $m$ have ratio tending to one.
\section{Moving endpoints and an exact integral count}
For $i\ge0$ define
\[
J_x(i)=\max\{j\ge i:F_k(j)-F_k(i)\le x\},
\qquad L_x(i)=J_x(i)-i.
\]
Then
\begin{equation}\label{exact}
s_k(x)=\sum_{i\ge0} L_x(i),
\end{equation}
because the permissible nonempty endpoints are precisely $i+1,\ldots,J_x(i)$. For integral $x>0$, any such endpoint satisfies $j\le x$: the last summand is $p_{j-1}^k\ge p_{j-1}\ge j+1$. Thus the sum is finite.

For a fixed $u\ge0$, put $i=\lfloor mu\rfloor$ and $v=(1+u^q)^{1/q}$. We claim
\begin{equation}\label{profile}
\frac{J_x(i)}m\longrightarrow v,\qquad
\frac{L_x(i)}m\longrightarrow f(u):=v-u.
\end{equation}
Indeed, if $u<t<v$, then $t^q<u^q+1$ and by \eqref{scaled}--\eqref{scale} the endpoint $\lfloor mt\rfloor$ is eventually permissible. If $t>v$, the inequality reverses, so that endpoint is eventually not permissible. Monotonicity then gives both bounds for $J_x(i)/m$ as $t\to v$. This establishes \eqref{profile} without needing a uniform inverse-function estimate.

For positive $m$, define the step function on $\R$
\[
g_x(u)=
\begin{cases}
L_x(\lfloor mu\rfloor)/m,&u\ge0,\\
0,&u<0.
\end{cases}
\]
The interval $[i/m,(i+1)/m)$ has length $1/m$, so \eqref{exact} becomes the exact equality
\begin{equation}\label{step}
\int_{\R}g_x(u)\,du=\frac{s_k(x)}{m^2}.
\end{equation}
The limit of $g_x$ equals $f$ on the nonnegative half-line and is zero on the negative half-line.

\section{Uniform integrable domination}
First, $L_x(i)\le m$ for every $i$. In fact, a block of length $L$ starting at $i$ has sum at least the sum of the first $L$ prime powers, so admissibility implies $F_k(L)\le x$. Second, monotonicity of the primes gives
\[
L_x(i)p_i^k\le x.
\]
By the prime number theorem, for sufficiently large $i$, $p_i\ge i\log i/2$. For sufficiently large $x$, the scale satisfies $m\ge2$ and $x\le2m^q(\log m)^k$, by \eqref{scale}. For $u>2$ and $i=\lfloor mu\rfloor$, we have $i\ge mu/2\ge m$. Uniformly for these $u$,
\[
p_i\ge \frac{i\log i}{2}\ge \frac{mu\log m}{4}.
\]
It follows that
\[
0\le g_x(u)\le
\begin{cases}
0,&u<0,\\
1,&0\le u\le2,\\
2\cdot4^k u^{-k},&u>2 .
\end{cases}
\]
Because $k>1$, the right side is integrable. The dominated convergence theorem applied to \eqref{step} and \eqref{profile} gives
\begin{equation}\label{I}
\frac{s_k(x)}{m^2}\longrightarrow I_q:=
\int_0^\infty\left((1+u^q)^{1/q}-u\right)\,du.
\end{equation}
In particular the improper integral converges.

\section{Evaluation of the integral and conclusion}
The profile is strictly positive on $[0,\infty)$ and the preceding majorant bounds it. With $h(u)=(1+u^q)^{1/q-1}$, direct differentiation shows
\[
\frac{d}{du}(u f(u))=2 f(u)-h(u).
\]
Here $h$ is integrable, since it is at most one for $u\in[0,1]$ and at most $u^{-k}$ for $u\ge1$. Also $u f(u)\to0$ as $u\to\infty$ by the majorant and $k>1$; at zero its value is zero. Integrating the derivative therefore yields
\[
2 I_q=\int_0^\infty(1+u^q)^{1/q-1}\,du
=\frac1q\int_0^\infty
y^{1/q-1}(1+y)^{1/q-1}\,dy.
\]
The last equality uses $y=u^q$. Euler's second beta integral, with $a=1/q$, $b=1-2/q$, gives
\[
I_q=\frac1{2q}B\left(\frac1q,1-\frac2q\right).
\]
Both parameters are positive since $q\ge3$, so the constant is positive. Combining \eqref{I} and \eqref{norm} proves the assertion for integral $x$. For arbitrary real $x\ge0$, every summand is integral, hence $s_k(x)=s_k(\lfloor x\rfloor)$, while the normalizing function at $\lfloor x\rfloor$ is asymptotic to its value at $x$. This completes the proof.

\begin{remark}[Square-power leading coefficient]
For $k=2$, the constant is $\tfrac32 B(1/3,1/3)$. For comparison with the leading coefficient $4\sqrt3$ displayed in the square-power bound of \cite{OSS}, symmetry of the beta integral and $(1-t)^{-2/3}\ge1$ on $0<t<1/2$ give
\[
\tfrac32 B(1/3,1/3)\ge9(1/2)^{1/3}>7>4\sqrt3.
\]
The middle strict inequality follows by cubing $7/9<(1/2)^{1/3}$. Thus the numerical coefficient in \cite[Theorem 1]{OSS} cannot be the true asymptotic upper coefficient. The comparison of the two limiting coefficients proves the incompatibility. Finite entries in Table~1 of \cite{OSS} alone could not do so because of the $o(1)$ term.

To locate the issue, write $M=m_k(x)$ and use $d$ for the block length. On p.~6 of \cite{OSS} the prime-counting upper estimate replaces $\log(x/d)$ by $\log x$ in a sum weighted by $d^{-1/k}$. In fact
\[
 \frac{\displaystyle\sum_{d\le M}d^{-1/k}\,\frac{\log x}{\log(x/d)}}
      {\displaystyle\sum_{d\le M}d^{-1/k}}
 \longrightarrow \frac{k+1}{k}.
\]
Indeed, for each fixed $0<\varepsilon<1$ the ratio inside the sum converges uniformly to $(k+1)/k$ on $\varepsilon M\le d\le M$, since $\log M/\log x\to 1/(k+1)$. It is bounded on the entire range by $\log x/\log(x/M)$. Integral comparison bounds the limiting weight fraction of $d<\varepsilon M$ by $\varepsilon^{1-1/k}$. Now let $\varepsilon$ decrease to zero. This corrects that step of the upper estimate. The exact coefficient comes from the endpoint integral above. The proof in \cite[pp.~9--10]{MS} already controls this logarithm by $\log(x/M)$, with an adjustment factor tending to $1+1/k$ as their cutoff increases.
\end{remark}
\section*{Formal verification and disclosure}
The accompanying Lean 4 project uses pinned Mathlib and TauCeti revisions. Its final theorem \texttt{Gleeful.original\_equivalent} states the asymptotic equivalent for all natural $k$ with $1<k$ on real thresholds. The theorem \texttt{Gleeful.mem\_realCount\_iff} identifies the literal admissible endpoint pairs. The prime-number asymptotic, discrete Stolz--Cesaro summation and Euler second beta integral are imported proved theorems; no custom axiom or assumption of the target result is introduced. The theorem \texttt{Gleeful.square\_constant\_exceeds\_2024} verifies the strict square-power comparison. The diagnosis of the weighted logarithm in the prior upper estimate is an ordinary argument. The proof development includes the endpoint maximum, exact step-function integral, uniform dominator, dominated convergence, normalizing limit, beta identity and real-threshold extension. Build and axiom-audit instructions are included with the source.

Research direction was provided by Daniel Cahill; the mathematical proof, manuscript and formalization were developed with AI assistance. The formal theorem was checked by the Lean kernel. The independent mathematical review and kernel verification are not assertions of journal peer review.


\begin{thebibliography}{9}\raggedright
\bibitem{OSS} Cathal O'Sullivan, Jonathan P. Sorenson and Aryn Stahl,
\emph{Algorithms and bounds on the sums of powers of consecutive primes},
INTEGERS \textbf{24} (2024), Article A4.
\href{https://math.colgate.edu/~integers/y4/y4.pdf}{Journal version};
\href{https://arxiv.org/abs/2204.10930}{arXiv:2204.10930}.
\bibitem{TWS} Janyarak Tongsomporn, Saeree Wananiyakul and J\"orn Steuding,
\emph{Sums of consecutive prime squares}, INTEGERS \textbf{22} (2022), Article A9, p.~2.
\href{https://math.colgate.edu/~integers/w9/w9.pdf}{Journal version}.
\bibitem{MS} Sara Moore and Jonathan P. Sorenson,
\emph{Explicit bounds and parallel algorithms for counting multiply gleeful numbers},
INTEGERS \textbf{26} (2026), Article A84.
\href{https://math.colgate.edu/~integers/aa84/aa84.pdf}{Journal version};
\href{https://arxiv.org/abs/2507.09012}{arXiv:2507.09012}.
\bibitem{PNT} Prime number theorem, formalization in Mathlib and TauCeti,
\href{https://github.com/TauCetiProject/TauCeti/blob/6126d8b4e2adda5ea6204123aea00939e34c7212/TauCeti/NumberTheory/NthPrime.lean}{\texttt{TauCeti/NumberTheory/NthPrime.lean}},
pinned revision \href{https://github.com/TauCetiProject/TauCeti/commit/6126d8b4e2adda5ea6204123aea00939e34c7212}{\texttt{6126d8b4e2adda5ea}}.
\bibitem{Beta} Euler beta function, NIST Digital Library of Mathematical Functions, Section 5.12,
\url{https://dlmf.nist.gov/5.12}.
\end{thebibliography}
\end{document}